\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Christopher D. Long},
  pdftitle={Extremality and the Riemann Hypothesis in Dihedral Modules of Formal Weight Enumerators},
  pdfkeywords={Riemann hypothesis analogue, zeta polynomials, dihedral invariants, formal weight enumerators, real-rootedness, validated computation}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\cF}{\mathcal F}
\newcommand{\cM}{\mathcal M}
\newcommand{\cE}{\mathcal E}

\newcommand{\cN}{\mathcal N}
\newcommand{\cB}{\mathcal B}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\allowdisplaybreaks[1]
\title{Extremality and the Riemann Hypothesis\\
in Dihedral Modules of Formal Weight Enumerators}
\author{Christopher D. Long}
\date{December 6, 2026}
\begin{document}
\maketitle
\begin{abstract}
We prove Duursma's analogue of the Riemann hypothesis for every
extremal MacWilliams anti-invariant in the dihedral families of
orders six and five at $q=4/3$ and $q=6-2\sqrt5$, respectively.
All zeta zeros lie on $|T|=q^{-1/2}$,
as suggested by Chinen's numerical observations.
An inverse-binomial transform leaves at most one real reciprocal
pair to exclude. Endpoint derivatives rule out this pair. At
$q=6-2\sqrt5$ the leading estimate degenerates,
and we use a beta-moment bound and an integration-by-parts certificate.
Rigorous finite calculations complete both proofs. For arbitrary
harmonic order we determine the sharp first weight, its coefficient
sign and the unique extremal. We also derive a degree-lowering identity
and prove a determinant recurrence attributed to Yamagishi.
\end{abstract}
{\small\noindent\textbf{Keywords.} Riemann hypothesis analogue, zeta polynomials, dihedral invariants, formal weight enumerators, real-rootedness, validated computation.\par}

\section{The two circle theorems}
Write $q=1+a$ with $a>0$ and let
$\sigma_q(x,y)=q^{-1/2}(x+ay,x-y)$.
For an integer $\ell\ge3$ define
\[
 G=x^2+ay^2,\qquad F=\operatorname{Re}(x+i\sqrt a\,y)^\ell,
 \qquad A=\frac{\operatorname{Im}(x+i\sqrt a\,y)^\ell}{\ell\sqrt a}.
\]
Real and imaginary parts here act on the coefficients.
Since $F^2+\ell^2aA^2=G^\ell$, the two modules
\[
 \cM_\epsilon=F^\epsilon\C[G,A^2]=F^\epsilon\C[G,F^2],
 \qquad \epsilon=0,1,
\]
describe the even and odd powers of $F$. If $q=\sec^2\theta$ for
$\theta=j\pi/\ell\in(0,\pi/2)$, the reflection $\sigma_q$ sends
$x+i\sqrt a\,y$ to $e^{i\theta}(x-i\sqrt a\,y)$, so its sign on
$\cM_\epsilon$ is $(-1)^{j\epsilon}$. When $\gcd(j,\ell)=1$,
$F$ coincides with $\varphi_{\ell,q}$ in Kaneko and Yamagishi
\cite[pp.~442--444, Proposition~2.1]{ky}. They derive this expression
from the Dickson polynomial formulas of Yamagishi \cite{yama}.

A normalized homogeneous polynomial has the form
$W=x^n+\sum_{w=d}^n A_w x^{n-w}y^w$ with $A_d\ne0$.
Its first weight is $d$, and it is \emph{extremal} if $d$ is as large
as possible for its degree in the indicated module. For $d\ge2$ the
Duursma zeta polynomial $P$ of degree at most $n-d$ is defined by
\begin{equation}\label{zeta}
 [T^{n-d}]\frac{P(T)(xT+y(1-T))^n}{(1-T)(1-qT)}
       =\frac{W(x,y)-x^n}{q-1}.
\end{equation}
Equating the coefficients of successive weights gives a triangular
system with nonzero diagonal. If $W\circ\sigma_q=\delta W$,
$\delta=\pm1$, the degree is $M=n+2-2d$ and, writing $Q(z)=P(z/\sqrt q)$,
\begin{equation}\label{fe}
 Q(z)=\delta z^M Q(1/z),\qquad Q(0)=A_d\big/\left(a\binom nd\right).
\end{equation}
See Duursma \cite{duursma} and the signed formulation
in \cite[p.~445, (2.1)]{ky}. Duursma's analogue of the Riemann
hypothesis for self-dual codes \cite[Definition~4.1]{duRH} asks for all zeros of $P$
to lie on $|T|=q^{-1/2}$. Under $T=q^{-s}$ this circle corresponds
to the line $\operatorname{Re}s=1/2$ on which the classical Riemann
hypothesis places the nontrivial zeros of $\zeta(s)$. In the signed setting
we use the same condition (RH). Equivalently, every zero of $Q$ has
modulus one. Equation~\eqref{fe} pairs reciprocal zeros but does not
by itself force them onto the unit circle.

\begin{theorem}\label{main}
Let $\ell=5$ or $6$, and put $q=\sec^2(\pi/\ell)$, respectively
$6-2\sqrt5$ or $4/3$. For every $k\ge0$ and $0\le r<\ell$ the unique
normalized extremal of degree $n=\ell+2\ell k+2r$ in $\cM_1$ satisfies RH.
\end{theorem}

The two assertions appear as observations in Chinen's report
\cite[\S5, internal pp.~8--9]{report}. The sign in that report is
negative. The theorem of Kaneko and Yamagishi \cite[Theorem~1.1]{ky}
treats the primitive generators, including $k=r=0$ here. The
positive-sign $4/3$ case is treated in \cite[Theorem~B]{long}, which also supplies
the Euler zero count and motivates our estimates at order six.
For the negative sign the transformed polynomial vanishes at both
endpoints, so the relevant quantities are its derivatives.

Section~\ref{weights} gives the sharp weights and the transport of
extremals. Section~\ref{reduction} bounds the number of exceptions
to RH by two when $k\ge2$. Sections~\ref{end}--\ref{gold} establish
the endpoint signs in unbounded degree. Section~\ref{finite} gives
the essential finite calculations, including $k=0,1$. The determinant
in Appendix~\ref{det} is independent of the circle argument.

\section{Sharp weights and differential transport}\label{weights}
\begin{theorem}\label{sharp}
For all $a>0$, $\ell\ge3$, and $\epsilon=0,1$, let
$n=\epsilon\ell+2\ell k+2r>0$, $k\ge0$, $0\le r<\ell$.
In $\cM_\epsilon$ the sharp bound is $d\le2k+2$.
Exactly one normalized form attains it. This form is real and
$(-1)^\epsilon A_{2k+2}>0$.
\end{theorem}
\begin{proof}
Set $x=1$, $t=y^2$, and write $G(t)=1+at$, $F(t)=F(1,y)$,
$A(1,y)=yB(t)$. Evaluating the imaginary part at
$\arctan\sqrt{at}=h\pi/\ell$ gives all roots of $B$, hence
\[
 B(t)=\prod_{1\le h<\ell/2}(1-a\cot^2(h\pi/\ell)t).
\]
Every coefficient of every negative integral power of $B$ is positive.
Put $N_0=\ell k+r$, $w=tB^2/G^\ell=t+O(t^2)$. The monomials of the
module show that every normalized candidate has the unique form
$F^\epsilon G^{N_0}H(w)$ with $\deg H\le k$, $H(0)=1$.
Indeed the successive basis terms start in distinct powers $t^i$.
In the inverse series $t=t(w)$ write
\[
 F(t(w))^{-\epsilon}G(t(w))^{-N_0}=\sum_{i\ge0}c_i w^i.
\]
The unique choice cancelling weights $2,\ldots,2k$ is its truncation
at $i=k$, giving $A_{2k+2}=-c_{k+1}$.
Writing $t=\tan^2\psi/a$ gives $w=\sin^2(\ell\psi)/(\ell^2a)$,
so $w'=BF/G^{\ell+1}$. For $\epsilon=1$, taking the residue after
substituting $w=w(t)$ into $F^{-1}G^{-N_0}w^{-i-1}\,dw$ gives
\begin{equation}\label{res}
 c_i=[t^i]G^{\ell i-N_0-1}B^{-2i-1}.
\end{equation}
For $\epsilon=0$, integrating the residue by parts instead gives
$c_i=-(N_0a/i)[t^{i-1}]G^{\ell i-N_0-1}B^{-2i}$ for $i\ge1$.
At $i=k+1$ the exponent of $G$ is $\ell-r-1\ge0$ and $N_0>0$
in the latter case. These formulas give the strict signs.
\end{proof}

In particular the odd sector at $6+2\sqrt5$ has positive MacWilliams
sign, although its first coefficient is negative. The following
specializations of $\cM_1$ address the weight questions of
\cite[Problem~4.2]{odd}, \cite[remark after Example~4.3]{tokyo}
and \cite[Problem~6.2(i)]{div}. Numbering for these three papers
always refers to the cited preprints. At $q=4/3$, Chinen proved the
invariant bound in all admissible degrees. For the negative sign he
proved the bound for $n\equiv6\pmod{12}$ \cite[Theorem~4.2]{tokyo},
a restriction he also records in \cite[\S4, p.~3]{kaken}.
Theorem~\ref{sharp} covers all six admissible residue classes for
that sign. We make no priority claim for individual bounds or transports.
\[
\begin{array}{cccl}
\toprule
 \ell & j & q & \text{sharp upper bound}\\
\midrule
 5&2&6+2\sqrt5&2\lfloor(n-5)/10\rfloor+2\\
 6&1&4/3&2\lfloor(n-6)/12\rfloor+2\\
 8&1,3&4\mp2\sqrt2&2\lfloor(n-8)/16\rfloor+2\\
 10&1,3&2\mp2/\sqrt5&2\lfloor(n-10)/20\rfloor+2\\
 12&1,5&8\mp4\sqrt3&2\lfloor(n-12)/24\rfloor+2\\
\bottomrule
\end{array}
\]

\begin{proposition}\label{trans}
If $r=0$, $k\ge1$, the normalized extremal $W$ maps to the
normalized extremal of degree $n-2$ by
$W^*=(\partial_x^2+a^{-1}\partial_y^2)W/(n(n-1))$.
In the MacWilliams eigenmodules above,
$P^*(T)=(T^2+(1-T)^2/a)P(T)$, and RH is equivalent in the two degrees.
\end{proposition}
\begin{proof}
For $\Delta=\partial_x^2+a^{-1}\partial_y^2$ direct differentiation gives
\[
 \Delta(G^sF^p)=4s(s+p\ell)G^{s-1}F^p+
 p(p-1)\ell^2 G^{s+\ell-1}F^{p-2},
\]
omitting terms with zero prefactors. The module is preserved. Since
$d\ge4$, normalization is unchanged and the first weight drops by two,
as required by Theorem~\ref{sharp} with indices $k-1,\ell-1$.
Applying the same derivative to \eqref{zeta} leaves $n-d$ unchanged
and gives the stated multiplier. By \eqref{fe} the resulting degree
$n+4-2d$ is at most $n-d$. The new zeros are $(1\pm i\sqrt a)/q$.
\end{proof}
For $\ell=6$, $q=4/3$, $\epsilon=1$, this is the transport from
$12k+6$ to $12k+4$ with factor $4T^2-6T+3$ suggested in
\cite[remark after Example~4.7]{tokyo}. Theorem~4.6 of that preprint
gives the invariant case $12k\to12k-2$. Chinen later reported an RH
equivalence between two extremal pseudo-invariant families at $q=4/3$
\cite[\S4, p.~3]{kaken}, without giving the degrees or multiplier there.

\section{At most one exceptional pair}\label{reduction}
Henceforth $\theta=\pi/\ell$, $\ell\in\{5,6\}$, $\epsilon=1$, and
$W$ is as in Theorem~\ref{main}. Assume $k\ge2$ and put
\[
 m=d-5=2k-3,\qquad L=n-\ell,\qquad N=L-2m,\qquad b_0=\ell-5.
\]
Thus $m$ is positive and odd. Normalize the symbol $p(X,Y)$ proportional
to $A(X,Y/a)$ by taking
\[
 p_5=5a^2X^4Y-10aX^2Y^3+Y^5,\qquad
 p_6=XY(X^2-Y^2)(X^2-9Y^2).
\]

\subsection{Harmonic reduction}
Let $H=p(\partial_x,\partial_y)W$. Its first $y$ power is $m$ with
coefficient
$\alpha_0=[X^{b_0}Y^5]p\,(n-d)^{\underline{b_0}}d^{\underline5}A_d<0$,
where underlines denote falling factorials. In scaled coordinates
$x,\sqrt a\,y$ the symbol is a constant times the same imaginary
harmonic as $A$. The two reflections $\sigma_q$ and $y\mapsto-y$
act orthogonally and give $A$ signs $+,-$, respectively.
The chain rule therefore gives $H$ signs $-,-$.
The orbit of $y=0$ under the generated rotation by $\theta$ comprises
the $\ell$ distinct lines of $A=0$, so $A^m\mid H$ with exact multiplicity
on each line. The quotient has signs $-,+$ and belongs to $\cM_1$.
Indeed, writing $Z=x+i\sqrt a\,y$, invariance under conjugation pairs
the terms $Z^i\bar Z^j$ with their reversals, and the negative rotation
sign forces $i-j$ to be an odd multiple of $\ell$. Each pair is a power
of $G$ times an odd multiple-angle harmonic, a member of $\cM_1$
by the Chebyshev formula. Counting degrees gives
\begin{equation}\label{diff}
 H=\alpha_0 A^mFG^r\{G^\ell-4\ell^2 a\lambda A^2\}
\end{equation}
for a real $\lambda$. Set
\[
 \cF(z)=\left.\frac{H(1+w,w)}{\alpha_0 w^m}\right|_{w=z/\sqrt q},
 \qquad R(z)=\sum_{j=0}^N\frac{[z^j]\cF}{\binom L{m+j}}z^j .
\]
The exact multiplicities at $y=0$ and $x=y$ give $\cF(0)=1$ and
$\deg\cF=N$. Applying $p(\partial)$ to \eqref{zeta} and setting
$(x,y)=(1+w,w)$ gives $[w^{m+j}]H(1+w,w)$ proportional to
\[
 \binom L{m+j}[T^{b_0+j}]
   \frac{p(T,1-T)P(T)}{(1-T)(1-qT)}
\]
with a constant independent of $j$. Factoring $p(T,1-T)$, removing
$T^{b_0}(1-T)(1-qT)$ and normalizing at zero yields
\begin{equation}\label{factor}
 R=c_0 E_\ell Q,\qquad
 E_5=(1+z)(z^2-3z+1),\qquad E_6=1-4z/\sqrt3+z^2 .
\end{equation}
The degree on the right is $N$ by \eqref{fe}, and $c_0<0$ by the
constant terms. In each case $E_\ell$ has exactly two off-circle zeros.

\subsection{The Euler count}
Write $\cE=x\,d/dx$. We include the argument from \cite[Lemma~3.1]{long}.
\begin{lemma}\label{euler}
For a positive real quadratic $D$, let $f=p_0/D^s$ be in lowest terms,
$s\ge1$, with decay order $d_0=2s-\deg p_0>0$. For $0<h\le d_0$ the
numerator of $(\cE+h)f$ has at most as many finite nonreal zeros as
$p_0$, counting multiplicity.
\end{lemma}
\begin{proof}
When $h<d_0$, $|x|^hf$ vanishes at both ends of each open half-line.
Rolle's theorem gives at least one additional real zero of $(\cE+h)f$
on each half-line, counting inherited multiplicities. Multiplicity at
zero is unchanged. The new numerator $(xp_0'+hp_0)D-sxp_0D'$ has degree
$\deg p_0+2$ and is nonzero at the roots of $D$, even when $h=d_0$.
At equality take the limit from below, using continuity of every
finite nonreal root cluster with multiplicity.
\end{proof}

\begin{proposition}\label{two}
For $k\ge2$, $Q$ has at most two zeros off the unit circle with multiplicity.
\end{proposition}
\begin{proof}
Let $\eta=e^{i\theta}$, $x=(\eta-z)/(1-\eta z)$ and
$D(x)=1-2\cos\theta\,x+x^2$. The beta integral gives, for $z>0$,
\begin{equation}\label{beta}
 \frac{R(z)}{L+1}=\int_0^1[t(1-t)]^m\cF_h(1-t,zt)\,dt
 =z^{L-m+1}\int_0^\infty\frac{v^m\cF(v)}{(v+z)^{L+2}}\,dv ,
\end{equation}
where $\cF_h(a_1,b_1)=a_1^N\cF(b_1/a_1)$. The first equality follows
termwise and holds for every $z$. Put $u=(1+\eta v)/(1+\bar\eta v)$.
In \eqref{diff}, the two linear forms $Z,\bar Z$ become
$1+\eta v,1+\bar\eta v$. Thus $v^m\cF(v)$ is proportional to
$(1+\bar\eta v)^L u^r(1-u^\ell)^m\cB(u^\ell)$ with
$\cB(t)=(1+t)\{t+\lambda(1-t)^2\}$. Substituting
$v=(u-1)/(\eta-\bar\eta u)$ in \eqref{beta} now gives
\begin{align}
 S(x)&=\int_1^{\eta^2}
 \frac{u^r(1-u^\ell)^m\cB(u^\ell)}{(1-\bar\eta xu)^{L+2}}\,du,\nonumber\\
 D(x)^{L+1-m}S(x)&\ \propto\
 (1-\eta x)^N R\big((\eta-x)/(1-\eta x)\big).\label{project}
\end{align}
In fact the prefactor of $S$ in $R$ is proportional to
$z^{L-m+1}/(1-\eta z)^{L+2}$. The integrand has numerator degree
at most $L$ and hence a rational primitive in $u$. We may continue
the integral rationally and expand near $x=0$ along the two segments
through $u=0$. Up to a nonzero common constant, $[x^j]S$ equals
\[
 \sin((j+r+1)\theta)\binom{L+1+j}{j}
 \int_0^1 t^{j+r}(1-t^\ell)^m\cB(t^\ell)\,dt .
\]
With $y=(j+r+1)/\ell$ and $(y)_s$ a rising factorial, the integral is
$m!M_0(y)/(\ell(y)_{m+4})$, by expansion of $\cB$ and beta integration,
where
\[
 M_0(y)=(2y+m+3)\{y(y+m+3)+\lambda(m+1)(m+2)\}.
\]
Since $m+3=2k$, cancelling the denominator against the binomial gives
\[
 S\ \propto\
 \prod_{h\in I}(\cE+h)\,M_0((\cE+r+1)/\ell)\,
 \frac{\sin((r+1)\theta)-x\sin(r\theta)}{D(x)},
\]
where $I=\{1,\ldots,L+1\}\setminus\{r+1+\ell i:0\le i\le2k\}$.
Apply the quadratic factor of $M_0$ first. Its output has real numerator
of degree at most five over $D^3$, hence at most four nonreal zeros.
Both poles persist since the highest derivative has nonzero leading
coefficient. The linear factor supplies one more shift $\ell k+r+1$.
Apply this and the shifts in $I$ in increasing order.
The coefficient of $x^{-j}$ in the original fraction at infinity is
$\sin((j-r-1)\theta)$, zero at every omitted index. Euler polynomials
preserve those zeros and a shift $h$ annihilates the coefficient at
index $h$. Thus just before each shift all earlier indices vanish,
and Lemma~\ref{euler} applies. The count stays at most four.

The transformation in \eqref{project} carries the real projective
line to the unit circle. Neither root of $D$ is a zero of the right
side, by the nonzero leading and constant coefficients of $R$.
Consequently $R$ has at most four off-circle zeros. Removing the two
from $E_\ell$ proves the assertion.
\end{proof}

\section{The endpoint tests}\label{end}
By \eqref{fe}, $Q$ is anti-reciprocal with positive leading coefficient.
Dividing by $z-1$ for $\ell=5$ or $z^2-1$ for $\ell=6$ leaves a
reciprocal polynomial of even degree. A nonreal off-circle zero would
require a quartet, excluded by Proposition~\ref{two}. A positive real
reciprocal pair gives a negative quadratic factor at $1$, and a negative
pair does so at $-1$. The other conjugate pairs on the circle contribute
nonnegative factors there. Hence strict positivity of the quotient at
both endpoints suffices. Since $E_\ell(1)<0$, $E_5'(-1)=5$ and
$E_6(-1)>0$, \eqref{factor} reduces these requirements to
\begin{equation}\label{tests}
 R'(1)>0,\qquad R'(-1)>0.
\end{equation}

\subsection{Derivative integrals}
Set $\kappa=4\ell^2 a/q$, $V=1+2z/\sqrt q+z^2$ and
$C=F(1+z/\sqrt q,z/\sqrt q)$. The factor $A(1+w,w)/w$ at $w=z/\sqrt q$
is
\[
 B_5^*(z)=(1+z)(1+\sqrt5\,z+z^2),\qquad
 B_6^*(z)=(1+7z/(2\sqrt3)+z^2)(1+4z/\sqrt3+z^2).
\]
Thus $\cF=(B_\ell^*)^m V^r C\{V^\ell-\kappa\lambda z^2(B_\ell^*)^2\}$.
Write $u=t(1-t)$, $\varepsilon=\pm1$, $h(t)=\cF_h(1-t,\varepsilon t)$.
In each case $h(1-t)=-h(t)$, as the factorizations below show.
Euler's homogeneous identity gives
$z\partial_z\cF_h(1-t,zt)|_{z=\varepsilon}=u h'+Nt h$.
Integrating by parts in \eqref{beta}, with boundary term $u^{m+1}h$,
therefore gives
\begin{equation}\label{deriv}
 \frac{\varepsilon R'(\varepsilon)}{L+1}
 =\int_0^1((L+2)t-m-1)u^m h(t)\,dt
 =-\frac{L+2}{2}I_\varepsilon,\quad
 I_\varepsilon=\int_0^1(1-2t)u^m h(t)\,dt .
\end{equation}
We need $I_+<0<I_-$. Put $v_\pm=1-(2\mp2/\sqrt q)u$.
For $\ell=6$ define
\[
 b_\pm=u\left(1-\left(2\mp\frac7{2\sqrt3}\right)u\right)
          \left(1-\left(2\mp\frac4{\sqrt3}\right)u\right),\qquad
 c_\pm=1+(-4\pm3\sqrt3)u+(21/2\mp6\sqrt3)u^2 .
\]
For $\ell=5$ define
\begin{align*}
 b_\pm&=u(1-(2\mp\sqrt5)u),\\
 c_+&=1+\tfrac14(5\sqrt5-7)u+\tfrac14(5\sqrt5-11)u^2,
 &c_-&=(1-5u)(1-5(1+\sqrt5)u/4).
\end{align*}
The homogeneous value of $C$ is $(1-2t)c_\pm$ for order six and for
the positive endpoint at order five. In these three cases
\begin{equation}\label{ints}
 I_\pm=\int_0^1(1-4u)c_\pm b_\pm^m v_\pm^r
          (v_\pm^\ell-\kappa\lambda b_\pm^2)\,dt.
\end{equation}
At order five and the negative endpoint $C$ gives $c_-$, but $(1+z)^m$
gives $(1-2t)^m$. These identities follow by substituting
$(x,y)=(1-t+\varepsilon t/\sqrt q,\varepsilon t/\sqrt q)$ in $F$.
Changing variables on each half of $[0,1]$ gives, for this last case,
\begin{equation}\label{goldint}
 I_-=2\int_0^{1/4} b_-^m(1-4u)^{m/2}c_-v_-^r
       (v_-^5-\kappa\lambda b_-^2(1-4u))\,du .
\end{equation}

\subsection{The residual coefficient}
Return briefly to $t=y^2$ at $x=1$. Define
\[
 B=(1-t)(1-\gamma t),\qquad
 \gamma=\begin{cases}9-4\sqrt5&\ell=5,\\1/9&\ell=6,\end{cases}
 \qquad C_0=G^{\ell-1-r}B^{-2k-3},\qquad
 J=\frac{[t^{k+2}]C_0 G^\ell B^{-2}}{[t^{k+1}]C_0}.
\]
By \eqref{res}, $J=c_{k+2}/c_{k+1}$. Put $D_0=(k-1)(2k-1)$ and
$A_0'=(k+2)(2k+3)$. The formulas for \eqref{diff} are
\begin{align}
 \lambda_5&=\frac{\cN_5-A_0' J/a}{100D_0},&
 \cN_5&=400k^2+150kr+350k+20r^2+45r+145,\label{lam5}\\
 \lambda_6&=\frac{\cN_6-9A_0'(5k+r+1)J}{432D_0(5k+r+2)},\label{lam6}
\end{align}
\noindent where
\[
 \cN_6=4320k^3+(1728r+6048)k^2+(270r^2+1458r+3798)k
       +20r^3+75r^2+619r+564 .
\]
Here and below a subscript on $\lambda$ may indicate the harmonic order.
For details of coefficient comparison, expanding the omitted tail of
the series in Theorem~\ref{sharp} gives
\[
 A_{d+2}/A_d=J+[t]F+(r-\ell)a+2(k+1)[t]B .
\]
Let $s_j=[X^{\ell-j}Y^j]p$. The ratio of the $y^{m+2}$ and $y^m$
coefficients of $H(1,y)$, computed first by differentiation and then
by \eqref{diff}, is
\begin{align*}
 &\frac{s_5(n-d-2)^{\underline{b_0}}(d+2)^{\underline5}A_{d+2}/A_d
       +s_3(n-d)^{\underline{b_0+2}}d^{\underline3}}
 {s_5(n-d)^{\underline{b_0}}d^{\underline5}}\\
 &\hspace{22mm}=m[t]B+[t]F+(r+\ell)a-4\ell^2a\lambda .
\end{align*}
Substitution yields \eqref{lam5}--\eqref{lam6}.

For $k\ge20$ we will use
\begin{equation}\label{rough}
 1<\lambda_5<5/2,\qquad 1/2<\lambda_6<6/5 .
\end{equation}
Indeed, writing $\nu=2k+3$, $c'_j=[t^j]C_0$, convolution with
$(1-t)^{-\nu}$ gives $c'_{j-1}/c'_j\le j/(\nu+j-1)$.
Consequently $c'_{k+2-j}/c'_{k+2}\le(7/20)^j$ for $0\le j\le k+2$.
For $h_j=[t^j]B^{-\nu}$ we have
$(j+1)h_{j+1}\le(j+\nu(1+\gamma))h_j$ by comparing coefficients
in $(1-t)(B^{-\nu})'$ and using the nonpositive nonconstant
coefficients of $(1-t)/(1-\gamma t)$.
Convolving with $G^{\ell-1-r}$, the decreasing forward-ratio bound
gives $c'_{k+2}/c'_{k+1}<4$. Indeed, the bounds for orders five and
six are $(156k+9)/(50(k-2))$ and $(29k-6)/(9(k-3))$, respectively,
using $\gamma<3/50$ at order five.
Thus $0<J<4(G^\ell B^{-2})(7/20)$, which is less than 24 and 20,
respectively. For order five,
$\cN_5-48A_0'-100D_0>0$ and $250D_0-\cN_5>0$ by expansion in
$k-20$ for each $r$, and $a>1/2$. For order six the polynomials
\[
 \cN_6-180A_0'(5k+r+1)-216D_0(5k+r+2),\qquad
 2592D_0(5k+r+2)-5\cN_6
\]
likewise have strictly positive coefficients in $k-20$ for $r=0,\ldots,5$.
This proves \eqref{rough}.

\subsection{Both positive endpoints}
For either order, $1\le c_+<4/3$, $v_+^r>1/2$, and $b_+$ is increasing.
The interval $u\ge6/25$ has weighted length
$\int_{2/5}^{3/5}(1-2t)^2\,dt=1/375$.
At order five $\kappa=25(5-\sqrt5)/2>34$. Up to $u=9/50$ we have
$b_+<19/100$, and from there on $b_+>187/1000$, making the bracket
in \eqref{ints} negative by \eqref{rough}. For $u\ge6/25$,
$b_+>253/1000$ and the bracket is less than $-1$. Therefore
\[
 I_+<\tfrac43(19/100)^m-\tfrac1{750}(253/1000)^m<0
 \qquad(k\ge20),
\]
since $(190/253)^{37}<1/1000$.
At order six $\kappa=36$. At $u=23/100$, $b_+<1/4$ and
$18b_+^2>1$, so the bracket is negative from there on.
For $u\ge6/25$ we have $b_+>129/500$ and $18b_+^2-1>1/10$.
It follows that
\[
 I_+<\tfrac43(1/4)^m-\tfrac1{7500}(129/500)^m<0
 \qquad(k\ge160),
\]
using $(125/129)^{317}<1/10000$. The displayed radical comparisons
follow, for example, by bounding each square root between consecutive
multiples of $10^{-5}$.

\subsection{The negative endpoint at order six}
We adapt the estimates of \cite[\S5.5]{long} to the factor $(1-4u)c_-$.
Here $b_-=u(1-A_1u)(1-A_2u)$ with
$4.02<A_1<4.03$, $4.309<A_2<4.31$ and $v_-=1-(2+\sqrt3)u$.
On $[0,1/10]$, $c_-$ is positive and decreasing,
$0\le b_-\le u(1-4u)^2$ and $v_-\ge1-15u/4$.
The cubic $(1-15u/4)^3-(20/3)u(1-4u)^2$ is positive there:
its second derivative is decreasing and positive, its terminal slope
is negative and its terminal value is $53/12800$. Since
$(20/3)^2>216/5>36\lambda$, the bracket in \eqref{ints} is positive.

On $3/40\le u\le9/100$ we have
\[
 c_->1/3,\quad 1-4u\ge16/25,\quad
 b_->351/10000,\quad v_-^r\ge(53/80)^5>1/8,\quad
 v_-^6-36\lambda b_-^2>1/40.
\]
For the bound on $b_-$ use the endpoint values of the concave lower
bound $u(1-4.03u)(1-4.31u)$, and for the bracket use $b_-\le1/27$.
The total $t$-length is $\sqrt{7/10}-4/5>3/100$.

For $1/10\le u\le1/4$ one has $|c_-|\le1$ by its quadratic formula,
$0<v_-<63/100$ and $|b_-|<341/10000$. Indeed, up to $1/A_2$ use the
decreasing upper bound $u(1-4.02u)(1-4.309u)$, whose convex derivative
is negative at $1/10$ and $1/4.309$. Thereafter both linear factors
have absolute value below $1/10$. Thus
$|v_-^r(v_-^6-36\lambda b_-^2)|\le(63/100)^6+(216/5)(341/10000)^2<1/8$.
Collecting the bounds,
\[
 I_->\tfrac1{60000}(351/10000)^m-\tfrac18(341/10000)^m>0
 \qquad(k\ge160)
\]
because $(341/351)^{317}<1/7500$. This completes the order-six tail.

\section{The negative endpoint at order five}\label{gold}
Here $\kappa=25(5-\sqrt5)/2$. Abbreviate
\[
 \alpha=2+\sqrt5,\quad \beta=(5+\sqrt5)/2,\quad b=b_-=u(1-\alpha u),
 \quad v=v_-=1-\beta u,\quad c=c_-,\quad F_0=b^2(1-4u).
\]
Write $I(\lambda)$ for \eqref{goldint}. The vanishing of the comparison
bracket at the dominant maximum of $F_0$ requires a sharper estimate
than \eqref{rough}.

\subsection{A positive measure}
The integrand changes sign, yet $I(\lambda)$ decreases strictly with
$\lambda$. Indeed, set $Z=F_0/v^5$. Direct differentiation gives
\[
 Z'=2bc/v^6,\qquad c^2+\kappa F_0/4=v^5 .
\]
The four successive intervals with endpoints
$0,1/5,\sqrt5-2,(\sqrt5-1)/5,1/4$ therefore map onto $[0,4/\kappa]$
with orientations $+,-,+,-$. Write $u_i(Z)$ for the four inverse
images in increasing order. Changing variables separately on these
intervals gives
\[
 I(\lambda)=\int_0^{4/\kappa} Z^{k-2}(1-\kappa\lambda Z)
 \sum_{i=1}^4(-1)^{i+1}v(u_i)^{5k+r+1}\sqrt{1-4u_i}\,dZ .
\]
The alternating sum is positive in the interior since its unsigned
summands decrease strictly. This proves the monotonicity.

\subsection{An upper bound for the residual coefficient}
Put
\[
 \lambda_0=1+\sqrt2/2,\qquad
 e_r=(33+17\sqrt2+r(6+4\sqrt2))/16+1/10,\qquad
 \Lambda=\lambda_0+e_r/(k-2).
\]
We show $\lambda<\Lambda$ for $k\ge500$.
Rescaling $t$ by $1/a$ in the coefficient formula for $J$ gives
\[
 \frac{J}{a}=
 \frac{[t^{k+2}](1+t)^{9-r}D(t)^{-2k-5}}
 {[t^{k+1}](1+t)^{4-r}D(t)^{-2k-3}},\qquad D(t)=1-2t+t^2/5.
\]
Let $h_j^{(\nu)}=[t^j]D^{-\nu}$, $\nu=2k+3$, and
$r_j=h_j^{(\nu)}/h_{j-1}^{(\nu)}$. With $a_\pm=1\pm2/\sqrt5$
and $X$ beta distributed with parameters $(\nu,\nu)$, expansion gives
\[
 \mathbb E\big[(a_+X+a_-(1-X))^j\big]=j!h_j^{(\nu)}/(2\nu)_j .
\]
Cauchy--Schwarz gives log-convexity of these positive moments.
Together with logarithmic differentiation of $D^{-\nu}$ this gives
\[
 r_{j-1}\le r_j\frac{j(j+2\nu-2)}{(j-1)(j+2\nu-1)},\qquad
 jr_j=2(j+\nu-1)-\frac{j+2\nu-2}{5r_{j-1}}\quad(j\ge2).
\]
Hence $k^2r_k^2-(6k^2+4k)r_k+k^2-1\le0$, so
$r_k\le(3k+2+\sqrt{8k^2+12k+5})/k$. Define
\[
 U_k=3+2\sqrt2+(2+3\sqrt2/2)/k+\sqrt2/(16k^2),\qquad
 \bar\rho=6-1/U_k .
\]
Squaring the proposed majorant $2\sqrt2 k+3\sqrt2/2+\sqrt2/(16k)$
for the radical gives excess $3/(8k)+1/(128k^2)$.
Thus $0<\rho:=r_{k+1}=6-1/r_k<\bar\rho<6$.

For reproducibility, the five rational functions
$L_r(\rho)=\lambda$ are specified below by $D_0L_r$.
\begin{align*}
 D_0L_0&=\frac{(500k^3+500k^2+155k+29)\rho-3500k^3-3800k^2-1275k-225}
 {50((20k+13)\rho-120k-81)},\\
 D_0L_1&=\frac{-2((50k^2+45k+7)\rho+500k^3+600k^2+265k+69)}
 {25((10k+7)\rho-70k-51)},\\
 D_0L_2&=((100k^2+160k+63)\rho+100k^2+40k+27)/200,\\
 D_0L_3&=\frac{2((50k^2+95k+51)\rho-10k-4)}{25(\rho+1)},\\
 D_0L_4&=\frac{(350k^2+805k+539)\rho-50k^2-125k-78}{100\rho}.
\end{align*}
To recover this list, use the linear recurrence for $h_j^{(\nu)}$
obtained by clearing the ratios above, starting with the consecutive
values $1,\rho$ at indices $k,k+1$ after division by $h_k^{(\nu)}$.
Apply twice the coefficient identity
\[
 8\nu h_j^{(\nu+1)}=5(j+1)h_{j+1}^{(\nu)}-(j+2\nu)h_j^{(\nu)}
\]
from differentiating $D^{-\nu}$. Expand the two powers of $1+t$ in
$J/a$ and substitute into \eqref{lam5}. The lowest required index
is $k-7$, so the symbolic calculation applies for $k\ge7$. Direct
coefficient extraction verifies the formulas at $2\le k\le6$.

All five functions increase on $0<\rho<6$ for integral $k\ge2$.
The first two denominators are negative there, the others positive.
For each displayed fraction $(a_1\rho+b_1)/(c_1\rho+d_1)$ the
determinant $a_1d_1-b_1c_1$ has positive coefficients in $k-2$.
For the last comparison form $\Lambda-L_r(\bar\rho)$, cancel common
factors, orient the denominator to have positive leading coefficient,
and substitute $k=500+X$. The numerator and denominator have degrees
$(7,8),(7,8),(4,5),(6,7),(6,7)$, respectively. All 75 coefficients
are strictly positive, as verified over $\Q(\sqrt2)$ in \cite{code}.
This proves $\lambda<\Lambda$ on the entire half-line.

\subsection{A certificate for integration by parts}
It remains to show $I(\Lambda)>0$. Define
\[
 U=1-(6+2\alpha)u+10\alpha u^2,\qquad
 u_0=\frac{5+\sqrt5-\sqrt{10}}{10\alpha},\quad
 u_1=\frac{5+\sqrt5+\sqrt{10}}{10\alpha}.
\]
We have $0<u_0<3/20<u_1$, $U=10\alpha(u-u_0)(u-u_1)$,
$F_0'=2bU$ and $B_0:=v^5-\kappa\lambda_0 F_0$ vanishes at $u_0$,
all by substitution. Set
\begin{align*}
 \tau_r&=10^{-6}(15235,9934,6477,4223,2754)_r,&
 h_r&=\frac{cv^rB_0}{2U}+\tau_r\frac{u-u_0}{u_1-u},\\
 w&=F_0^{k-2}\sqrt{1-4u},&
 p_{k,r}&=bcv^r((k-2)B_0-\kappa e_r F_0).
\end{align*}
Here the tuple is indexed from zero, and $h_r$ is regular on $[0,3/20]$.
We have $(k-2)I(\Lambda)/2=\int_0^{1/4}wp_{k,r}\,du$.
Differentiating $w F_0 h_r$ gives
\begin{align}
 wp_{k,r}-(w F_0 h_r)'&=wbq_{k,r},\label{ibp}\\
 q_{k,r}&=20\alpha\tau_r(k-2)(u-u_0)^2-2Uh_r
      -b(1-4u)h_r'+2bh_r-\kappa e_r F_0cv^r.\nonumber
\end{align}
We give the finite polynomial tests for the two signs
\begin{equation}\label{bern}
 q_{500,r}>10^{-4}\quad(0\le u\le3/20),\qquad h_r(3/20)>0 .
\end{equation}
Put $D_1=u_1-u$ and $J_r=-cv^r(B_0/(u-u_0))/(20\alpha)+\tau_r(u-u_0)$,
so $h_r=J_r/D_1$. Exact division gives a polynomial $J_r$.
Its value at $3/20$ is positive, and
$D_1^2(q_{500,r}-10^{-4})$ is a polynomial of degree $9+r$.
On each $[j/200,(j+1)/200]$ for $0\le j<30$ all its Bernstein
coefficients are positive. Explicitly, for a polynomial $P$ of degree
$n_0$ on $[l,h]$, write $P(l+(h-l)t)=\sum a_j t^j$ and check
\[
 \sum_{j=0}^i a_j\binom ij\big/\binom{n_0}j>0
 \qquad(0\le i\le n_0).
\]
These are the coefficients in the nonnegative basis
$\binom{n_0}i t^i(1-t)^{n_0-i}$, which sums to one.
The 1,800 signs and the boundary values in \eqref{bern} are checked
in \cite{code}. The arithmetic uses $\Q(\sqrt2,\sqrt5)$, with signs
obtained by interval evaluation in $\sqrt2+\sqrt5$, enclosing each
radical by integer square roots at denominator $10^{30}$.

Now $q_{k,r}-q_{500,r}=20\alpha\tau_r(k-500)(u-u_0)^2\ge0$.
In \eqref{ibp} the lower boundary term is zero, the upper one positive
at $3/20$, and $b\ge0$ on the interval. Hence
\[
 \int_0^{3/20}wp_{k,r}\,du>10^{-4}\int_0^{3/20}wb\,du
 >\frac3{80000000}(99/50000)^{k-2}.
\]
For the second bound restrict to $[9/100,1/10]$, where
$F_0>99/50000$, $b>1/20$ and $\sqrt{1-4u}>3/4$.
On $[3/20,1/4]$ we have $0\le F_0<3/2500$.
The two central polynomial bounds and the last upper bound follow
by the same Bernstein test on respectively two, two and twenty equal
subintervals. Also $|b|<1/16$ on $[0,1/4]$ by the quadratic formula,
$|c|\le1$ by its two factors, and $0<v\le1$.
Since $\kappa\lambda_0<60$ and $\kappa e_r<250$,
$|p_{k,r}|\le67(k-2)/1000+3/160<k/10$ on the last interval.
Its contribution has absolute value below $(k/100)(3/2500)^{k-2}$.
At $k=500$, $5(20/33)^{498}<3/80000000$, and the ratio decreases
thereafter since $20(k+1)/(33k)<1$. This proves $I(\lambda)>I(\Lambda)>0$
for $k\ge500$.

\section{Finite completion and reproducibility}\label{finite}
We specify the finite calculations in the proof. All residue classes
$0\le r<\ell$ are included in each line. The source and archived output
are fixed in \cite{code}.
\begin{center}
\begin{tabular}{clrl}
\toprule
$\ell$ & Range & Cases & Test\\
\midrule
6 & $k=0,1$ & 12 & 156 circle zeros by validated signs\\
6 & $2\le k<160$ & 948 & Both derivative signs\\
5 & $k=0,1$ & 10 & 100 circle zeros by Sturm counts\\
5 & $2\le k<20$ & 90 & Positive endpoint derivative\\
5 & $2\le k<500$ & 2,490 & Negative endpoint integral\\
\bottomrule
\end{tabular}
\end{center}
For the first two values of $k$ we construct $W$ by triangular
cancellation and solve \eqref{zeta}. At order six, divide by $qT^2-1$,
normalize the constant term to one and let the quotient be $p(T)$ of
degree $2g$. The real function $z^{-g}p(z/\sqrt q)$ on $|z|=1$
is evaluated on the upper semicircle using a uniform mesh on the circle.
Its size is the first power of two strictly greater than $12g$. The discrete
Fourier transform uses Arb balls \cite{arb} at $150+2g$ bits. Ignoring
intervals containing zero gives $g$ sign changes. Conjugation and the
two removed roots exhaust the degree. At order five, write
$Q(z)/(z-1)=z^g H(z+z^{-1})$ by expanding $z^j+z^{-j}$ recursively.
The signed remainder sequence of $H,H'$ in $\Q(\sqrt5)$ ends in a
nonzero constant and its variation drops by $g$ from $-2$ to $2$,
neither of which is a root. Each trace root supplies two circle roots.

For the order-six derivatives calculate $R(\sqrt q\,T)$ over $\Q$ by
\eqref{lam6} and the coefficient transform. Its derivative at
$T=\pm\sqrt3/2$ has values $a_1\pm b_1\sqrt3/2$, and in all cases
$a_1>0$, $a_1^2>3b_1^2/4$. For the order-five positive endpoint
evaluate $R'(1)$ directly in $\Q(\sqrt5)$.

For the order-five negative endpoint put
\[
 B_j=\int_0^{1/4}u^j(1-4u)^{k-3/2}\,du,\qquad
 \mu_j=B_m^{-1}\int_0^{1/4}u^{m+j}(1-\alpha u)^m(1-4u)^{k-3/2}\,du.
\]
Initialize $\mu_0,\mu_1$ by binomial expansion with
$B_{j+1}/B_j=(j+1)/(4(j+k+1/2))$. Integrating the derivative of
the product of the $\mu_j$ integrand and $u(1-\alpha u)(1-4u)$ gives
\[
 \alpha(4j+20k-18)\mu_{j+2}
 =((\alpha+4)j+4\alpha(k-1)+12k-10)\mu_{j+1}-(j+2k-2)\mu_j .
\]
Compute through $\mu_{11}$ and test
$\sum_{j=0}^{11}[u^j]\{cv^r(v^5-\kappa\lambda F_0)\}\mu_j>0$.
This equals $I(\lambda)/(2B_m)>0$ in all 2,490 cases. Signs in
$\Q(\sqrt5)$ reduce to rational comparisons by squaring when terms
have opposite signs. Together with the two tails and \eqref{tests}
this proves Theorem~\ref{main}.

The finite calculations use three programs from \cite{code}.
\begin{small}
\begin{verbatim}
verify_negative_q43_rh.py
verify_small_golden_endpoint.py
verify_small_golden_rh_completion.py
\end{verbatim}
\end{small}
Run each with
Python, assertions enabled and default arguments, using python-flint
0.9.0 \cite{flint} and SymPy 1.14.0 \cite{sympy}. Keep the three files together with
\texttt{small-golden-rh-certificates.json}. The last program rebuilds
and compares the polynomial certificate data. The middle program
checks just the positive endpoint and the initial cases for order five,
and the last program completes its negative endpoint.

\appendix
\section{A harmonic proof of the binomial determinant}\label{det}
Chinen \cite[Conjecture~6.1 and acknowledgment, p.~16]{div}
credits Masakazu Yamagishi with the conjectured recurrence for $n\ge2$.
Yamagishi \cite{yama} relates existence to Chebyshev polynomials.
An existence criterion alone does not specify the multiplicities or
the constant factor of the determinant. We give a direct derivation
for the matrix of \cite[Corollary~2.2, (2.5)]{div}, including the
initial step $n=1$, without claiming priority for the identity.
Let $T_s$ be the Chebyshev polynomial of the first kind and put
\[
 D_n(q)=\det_{0\le\nu,i\le n}
 \left(\binom{2n-2i}{\nu}+q^{n-\nu}\binom{2n-2i}{2n-\nu}\right)
\]
with out-of-range entries in the binomial coefficients taken as zero.
For $N'=n(n+1)/2$ we have
\[
 D_n(q)=2^{n+1}(-1)^{N'}\prod_{s=1}^n q^{s/2}T_s(q^{-1/2}).
\]
In particular, $D_0=2$ and
$D_n=2(-1)^n q^{n/2}T_n(q^{-1/2})D_{n-1}$ for $n\ge1$.

To prove this, first take $q>1$ and $\cos\theta=q^{-1/2}$ with
$0<\theta<\pi/2$. For any form let $E$ extract coefficients of degrees
$0,\ldots,n$ after setting $(x,y)=(1+t,1)$. Our matrix has columns
$E(m_i+m_i\circ\sigma_q)$ for $m_i=x^{2n-2i}y^{2i}$, since the second
term specializes to $q^{-n}t^{2i}(t+q)^{2n-2i}$.
With $Z=x+i\sqrt a\,y$, use the forms
\[
 H_s=G^{n-s}\operatorname{Re}Z^{2s},\qquad
 K_s=G^{n-s}\operatorname{Re}(e^{-is\theta}Z^{2s})\quad(0\le s\le n).
\]
Then $H_s+H_s\circ\sigma_q=2\cos(s\theta)K_s$.
Let $B$ have columns the coordinates of $H_s$ in the $m_i$, and $C$
have columns $E(K_s)$. It follows that
$D_n\det B=\det C\prod_{s=0}^n2\cos(s\theta)$.

Write $X=x^2,Y=ay^2$. Since
$H_s=(X+Y)^nT_s((X-Y)/(X+Y))$,
\[
 \det B=a^{N'}(-2)^{N'}2^{n(n-1)/2}=(-1)^{N'}2^{n^2}a^{N'} .
\]
The three factors come from scaling $Y$, substituting $(X+Y,X-Y)$
and taking Chebyshev leading coefficients. The degree-$n$ symmetric
power raises a two-by-two determinant to $N'$, by multiplying eigenvalues
for diagonalizable matrices and then using polynomial continuation.
After specialization, put $R_0=t^2+q$.
Then $G=R_0+2t$ and
$V_0=\operatorname{Re}(e^{-i\theta}Z^2)=R_0/\sqrt q+2\sqrt q\,t$.
Since $K_s=G^nT_s(V_0/G)$ and $E(R_0^{n-i}t^i)$ form a triangular
matrix with diagonal $q^{n-i}$, we obtain
\[
 \det C=q^{N'}(2a/\sqrt q)^{N'}2^{n(n-1)/2}=2^{n^2}a^{N'}q^{N'/2}.
\]
This gives the product. Each $q^{s/2}T_s(q^{-1/2})$ is polynomial
in $q$ by parity, so the identity holds identically.

\section*{Acknowledgment of AI assistance}
AI tools, including OpenAI ChatGPT, were used in developing the arguments,
preparing the manuscript, and auditing the algebra, computations, and
references, under the direction of Christopher D. Long.

\end{document}